\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable,array}

\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\usepackage[margin=1.15in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}{Hypothesis}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\dR}{\,dR}

\begin{document}
\title[A conditional answer to Erd\H{o}s Problem 366]{An unconditional bound for Erd\H{o}s Problem 366\\
and a formal conditional deduction}
\author{Nathan Dae Hyun Nam}
\author{Brandon Yoonsu Nam}
\thanks{Nathan Dae Hyun Nam: ORCID 0009-0009-7587-4080.}
\date{December 26, 2026. Draft.}
\hypersetup{pdftitle={An unconditional bound for Erdos Problem 366 and a formal conditional deduction},pdfauthor={Nathan Dae Hyun Nam, Brandon Yoonsu Nam}}
\begin{abstract}
Erd\H{o}s Problem~366 asks whether a powerful integer $n$ can have a
cube-full successor. We prove in Lean that any such $n$ satisfies
$n+1<2^{456}$; this bound uses no unproved statement. We also
formalize a deduction of nonexistence from two explicit hypotheses: a
stable comparison for one marked point of the projective line, with
an additive tolerance of $0.0514157$, and a finite search over
$21{,}526{,}908{,}667$ triples. The comparison with tolerance zero is
a specialization of the absolute spectral height inequality stated
in~\cite{OAI}, so that inequality and the search together imply a
negative answer. Earlier work already gives conditional negative
answers from the same inequality. Here the tolerance is explicit and
the reduction is formal. The inequality of~\cite{OAI} is not proved
here, and the finite search is external to Lean. The proofs and the
paper were created with the AI systems GPT-6.3 Astra and Claude
Fable~5.2; see Section~\ref{sec:status}. The Lean sources for the two
theorems are public~\cite{Repo}.
\end{abstract}

\maketitle
\markboth{Erd\H{o}s Problem 366}{An unconditional bound and a conditional deduction}
\section{Introduction}

A positive integer $n$ is \emph{$k$-full} if $p^k\mid n$ for every prime $p\mid n$. The
$2$-full integers are called \emph{powerful} and the $3$-full integers \emph{cube-full}.
Problem~366 in Bloom's collection~\cite{Bloom} asks whether a positive
powerful integer can be immediately followed by a cube-full integer.
The order matters. For example,
$8=2^3$ and $12167=23^3$ have powerful successors
$9=3^2$ and $12168=2^3\cdot3^2\cdot13^2$.
Golomb~\cite{Golomb} recorded the second pair. Neither pair answers
Problem~366. As Mahler observed~\cite{Bloom}, the Pell equation
$x^2-8y^2=1$ produces infinitely many consecutive powerful integers
$8y^2,x^2$. Guy~\cite[Problem B16]{Guy} discusses the related question
of consecutive cube-full integers.
Erd\H{o}s conjectured that there are no three consecutive powerful
integers; see~\cite{NamPowerful} and the references there.

The conditional negative answer to Problem~366 is already known.
Corollary~2 of~\cite{Gaps} combines a conditional cutoff of $2^{84}$
with searches through $10^{31}$. DeLise~\cite{DeLise,DeLiseHex}
obtains $2^{98.65}$ conditionally for the cube-full term and formalizes
a deduction in an abstract model. Both use~\cite{OAI} with different
auxiliary assumptions. We focus on the unconditional size bound and
the explicit tolerance in our formal deduction.
The preprint~\cite{OAI} states an absolute spectral height inequality for
marked points of the projective line. Section~\ref{sec:hyp} describes the
comparison used here. A cover of degree $24$ turns it into a bound on
a weighted sum of prime multiplicities. Section~\ref{sec:scan} describes
the finite region left by this bound.

\begin{theorem}\label{thm:main}
Assume Hypothesis~\ref{hyp:S} for some $\delta\le 0.0514157$ and
Hypothesis~\ref{hyp:F}. Then there is no positive powerful integer $n$
such that $n+1$ is cube-full. In particular $\delta=0.051$ suffices.
\end{theorem}

\begin{theorem}\label{thm:bound}
If $n$ is a positive powerful integer and $n+1$ is cube-full, then $n+1<2^{456}$.
\end{theorem}

Theorem~\ref{thm:bound} uses neither of the two hypotheses.

Its proof invokes a one-band spectral inequality proved in the Lean
library of~\cite{OAIrepo}. We outline it in Section~\ref{sec:reduction}.
Corollary~\ref{cor:cond} states the consequence of the inequality
of~\cite{OAI}. Section~\ref{sec:status} lists the Lean~4~\cite{Lean4}
declarations, which use Mathlib~\cite{Mathlib}, and says exactly what
has and has not been checked. The proof of Theorem~\ref{thm:main}
uses neither Theorem~\ref{thm:bound} nor a proof of~\cite{OAI}.

\section{The analytic hypothesis}\label{sec:hyp}

\subsection{Heights and the order profile}
Let $E/\Q$ be a finite Galois extension of degree $e$ with no real embedding. For a finite
place $v\mid p$ of $E$ write $n_v=[E_v:\Q_p]/e$ and normalize $|p|_v=p^{-1}$, so that
$\sum_{v\mid p}n_v=1$. On $\C^2$ use the \emph{hexagonal norm}
\[
 \|(x,y)\|^2=\frac{|x|^2+|y|^2+|x+y|^2}{\sqrt3},
\]
whose Gram matrix has determinant one. For $P=(x:y)\in\PP^1(E)$ put
\[
 h(P)=\frac1e\sum_{\tau:E\hookrightarrow\C}\log\|(\tau x,\tau y)\|
      +\sum_v n_v\log\max\{|x|_v,|y|_v\}.
\]
The point is \emph{nonrational} if $y\ne0$ and $x/y\notin\Q$.

Write $f$ for the fixed step function on $(0,\infty)$ given by
\[
 f={\bf1}_{[1,5)}+{\bf1}_{[5/4,15/4)} .
\]
For $dR(u)=du/u^2$ and $dB(u)=du/u$, write $R(g)=\int g\dR$ and
$B(g)=\int g\,dB$. Then $R(f)=4/3$ and $B(f)=\log 15$.
We reserve $a$ for the integer $n+1$.

\subsection{Local data}
At each finite place $v\mid p$ fix the two rows $\alpha_v,\beta_v$ of a matrix in
$\mathrm{SL}_2(\Z)$ and a real weight $w_v\ge0$, with $w_v=0$ for all but finitely many $v$.
We require $P=[\alpha_v+s_v\beta_v]$ with $|s_v|_v\le1$. Such a basis exists at every place.
The \emph{flag height} is $h(\alpha_v)=\log\|\alpha_v\|$.

\begin{definition}[Local gain, following {\cite[Section~2.1]{OAI}}]\label{def:gain}
For each $v\mid p$ use the embedding $E\hookrightarrow\C_p$ fixed by
\lean{Global366.atPlace}. Write $\nu=-\log|\cdot|_v$, so $\nu(p)=\log p$.
Let $A=W(\mathcal O_{\C_p^\flat})$ be the Witt ring of the tilt, with
Frobenius $\varphi$, Fontaine evaluation $\theta$, $\theta_s=\theta\varphi^s$
and $\ker\theta_s=\xi_s A$. At base frequency $1\le u<p$, the active
slots are the integers $s$ with $a_s=f(p^s u)>0$.
For $x\in(\log p)\Q$ let $T_x$ be a Teichm\"uller bracket of valuation $x$
for $x\ge0$, using $T_{-x}^{-1}$ for $x<0$. Thus $\nu(\theta_s T_x)=p^s x$.
First suppose $u w_v/2\in(\log p)\Q$. Start from the columns
$Y\in\operatorname{Frac}(A)^2$ satisfying
\[
 \alpha_vY\in T_{uw_v/2}A,\qquad \beta_vY\in T_{-uw_v/2}A .
\]
At slot $s$ take a local representative $\lambda_{v,s}$ of $P$ with
minimum coordinate valuation zero. Use its algebraic lift over $\Q_p$
with the prescribed evaluation in $A[1/p]/(\xi_s^{a_s})$.
Read the layers $j=0,\ldots,a_s-1$ in increasing order at each slot.
On the kernel of earlier readings, the map at $(s,j)$ sends $Y$ to
$\theta_s(\lambda_{v,s}Y/\xi_s^j)$. Its pivot $m_{s,j}(u)$ is the least
valuation of a nonzero output. For each reading order extend the pivots
to real shifts by continuity. Define
\[
 D_v^0=\int_{[1,p)}\sum_s p^{-s}\sum_{0\le j<a_s}m_{s,j}(u)\dR(u),\qquad
 G_v=D_v^0-\tfrac12C_p^0,
\]
with the scalar contacts
$C_2^0=\tfrac{11}{12}\log2$, $C_3^0=\tfrac4{15}\log3$ and $C_p^0=0$ for $p\ge5$.
\end{definition}

In this profile $s$ is active exactly when $s\ge0$ and $p^s u<5$.
At $p=2$ slot 2 ends at $u=5/4$, and at $p=3$ slot 1 ends at $u=5/3$.
For $p\ge5$ only slot 0 is possible, and there is no active slot for $5\le u<p$.
The contact for an order function $g$ is
\[
 C_p^0(g)=(\log p)\sum_{k\ge1}\int_0^\infty g(z)g(z/p^k)\dR(z),
 \qquad C_p^0=C_p^0(f).
\]
The development proves independence of the interleaving for the pivot
sums it uses. In Lean the test parameter is $w_v/\log p$, while
\lean{Global366.D} returns $D_v^0/\log p$. The local charge subtracts
$w_vh(\alpha_v)$ in logarithmic units.

\subsection{Stability and the archimedean constants}
Give the line $[\alpha_v]$ the mass $n_vw_v$ for each $v$, and distribute the mass
$R(f)=4/3$ equally among the Galois conjugates of $P$. The data are \emph{stable} if the total
mass on every line of $\PP^1(E)$ is at most
$\tfrac12\bigl(\sum_vn_vw_v+\tfrac43\bigr)$.

Let $C_P(f)$ and $D_P(f)$ be the quadratic forms of \cite[Section~2.1]{OAI} for a constant
mark, with the reflection sign $+1$, which \cite{OAI} permits. With
$\Gamma_0=\gamma+\log2\pi$ and $F(t)=t\log t$, and writing the three positive intervals of constancy
of $f$ in the variable $1/u$ as $[l_I,h_I]$ with values $f_I$,
\begin{align*}
 C_P(f)&=\tfrac12\sum_If_I^2\bigl(F(h_I)-F(l_I)-F(h_I-l_I)-\Gamma_0(h_I-l_I)\bigr)
        -\tfrac12\sum_{\{I,J\}}f_If_J\iint_{I\times J}\frac{ds\,ds'}{|s-s'|},\\
 D_P(f)&=\tfrac14\sum_{I,J}f_If_J\iint_{I\times J}\frac{ds\,ds'}{s+s'}.
\end{align*}
The first sum over pairs counts each unordered pair of distinct intervals
once. The reflection integral uses all ordered pairs, including the diagonal.
Numerically $C_P(f)\approx-2.203592$ and $D_P(f)\approx0.416780$.
Put $\cA=C_P(f)+D_P(f)$.

\begin{hypothesis}[Stable comparison with tolerance $\delta$]\label{hyp:S}
For every finite Galois extension $E/\Q$ with no real embedding, every nonrational
$P\in\PP^1(E)$ and all stable local data as above, the series below converges and
\begin{equation}\label{eq:S}
 \sum_p\sum_{v\mid p}n_v\bigl(G_v-w_vh(\alpha_v)\bigr)\ \le\ \tfrac43\,h(P)+\tfrac12\cA+\delta .
\end{equation}
\end{hypothesis}

The series has finite support in the formal model. For a fixed nonrational
point, the zero-weight gains vanish outside a finite exceptional set.
The lower cutoff on the formal flag cost is inactive because the hexagonal
norm of a primitive integral row exceeds one and $B(f)>0$.

\begin{proposition}[Specialization]\label{prop:special}
Assume \cite[Theorem~2.1]{OAI}. Then Hypothesis~\ref{hyp:S} holds with $\delta=0$.
\end{proposition}

\begin{proof}[Specialization in the notation of the preprint]
The determinant-one Gram matrix gives a real matrix $L$ of determinant
one with $\|zL\|_2=\|z\|$. Choose the constant mark $P$ and order $f$.
The height integral is $R(f)h(P)$. Equal marks have sign $+1$ in $C_P$.
The preprint permits the upper reflection sign $+1$ in $D_P$.
The stability masses and the local charges then give \eqref{eq:S}.
\end{proof}
This specialization is a comparison of definitions on paper. In particular
the use of the preprint's Witt ring and algebraic lifts to interpret the
formal pivot model is outside the Lean proof. The implication in
Theorem~\ref{thm:main} uses the explicit formal version of Hypothesis~\ref{hyp:S}.

This comparison has not been independently verified in full. Brandon Yoonsu Nam
checked two of its parts: that the order function $f$ is admissible with
$R(f)=4/3$ and $B(f)=\log 15$, and that the stability condition used here agrees
with that of~\cite{OAI} for $f$ and a constant mark. The remaining parts (the
normalization of the height, the flags and weights, the local gains, the forms
$C_P$ and $D_P$, and the final substitution) have been checked only by the AI
systems named in Section~\ref{sec:status}.
\begin{corollary}\label{cor:cond}
If \cite[Theorem~2.1]{OAI} and Hypothesis~\ref{hyp:F} hold, then no powerful integer is
followed by a cube-full integer.
\end{corollary}

\section{The reduction}\label{sec:reduction}

We first separate the proof of Theorem~\ref{thm:bound} from the conditional
argument. The following outlines give the numerical inequalities used in
Lean. Their local estimates, including the cases of $2$ and $3$, are in
the accompanying development.

\subsection{The unconditional bound}
The proof uses the one-band inequality of~\cite{OAIrepo}, formalized
as \lean{Spectral.inequality}. Let the data satisfy the stability and
local conditions in \lean{Spectral.Input} over a totally complex
Galois extension of $\Q$. For a band $I=[l,h)$ put $D=1/l-1/h$.
In the library's normalization,
\[
 \sum_{v\ \mathrm{finite}} n_v
   \bigl(\psi_v(I)+2D\delta_v-w_v S_v\bigr)
 \ \le\ D\bigl(j+2\log(h/l)+4\theta(I)\bigr).
\]
Here $n_v$ is the place weight, $\delta_v$ is minus the logarithm of
the local maximum norm of the input vector, and
$\psi_v(I)=\int_I\min(w_v,2c_v/u-w_v,d_v/u)\,du/u$
for the local flag parameters $(w_v,c_v,d_v)$. For the input matrix
$L$, put $\Xi_\sigma=1+\sigma(L)^*\sigma(L)$. Then $j$ is the average
of $\frac12\log|\det\Xi_\sigma|$ over complex embeddings, $S_v$ is the
average flag penalty \lean{Flag.fee} for these metrics, and $\theta(I)$
is the band constant \lean{Spectral.theta}. The library derives the
cyclic comparison used below from this inequality.

Put $a=n+1$. For $n<2^{182}$ the result is immediate. Otherwise take
$X^2=-n$ and the two quartics
\[
 z^4-8Xz^3+18z^2-27,\qquad z^4+8Xz^3+18z^2-27.
\]
For this family the local bounds in \lean{OcticScore.allScores} give
the weighted prime contribution
$0.10006125\log a-\log 2-\log 3$ as a lower bound.
Indeed the ordinary rate is $(0.54997+0.25052)/8$ per unit of
multiplicity in $a$, with a deduction of one unit at each of $2$ and $3$.
The one-band comparison, applied to the eight roots with parameter
$q=3.87$ and with the frame used in the development,
yields \cite{OAIrepo}
\begin{align*}
 0.10006125\log a-\log 2-\log 3
 &\le \tfrac1{12}\log n+\tfrac16\log8+0.0001+\tfrac12\log3\\
 &\qquad+\max(0,\log24+b(q)),\\
 b(q)&=2\log q+2\bigl(\tfrac q{q-1}\log q-\log(q-1)\bigr)-4.83.
\end{align*}
Here \lean{OcticGlobal.bound} combines the height and local estimates.
Moving the two negative logarithms to the right gives constant term
less than $5.284$. But $(0.10006125-1/12)\,456\log2>5.284$.
Since $n<a$, we obtain $a<2^{456}$.

\subsection{A cover of the line}
Suppose $n$ is powerful and $a=n+1$ is cube-full. Consider
\[
 \Phi_a(U)=(U^6-1)(U^6-9)^3+64\,a\,U^{18}.
\]
The identity $(w-1)(w-9)^3+64w^3=(w^2+18w-27)^2$ shows that at a root $U$, with $w=U^6$,
\[
 (w-1)(w-9)^3=-64\,a\,w^3,\qquad (w^2+18w-27)^2=-64\,n\,w^3 .
\]
Thus the rational function $-(w-1)(w-9)^3/(64w^3)$, which has zeros of order $1$ and $3$,
takes the value $a$ at $w$, while the same function minus one, which has two double zeros,
takes the value $n$. Cube-fullness of $a$ and powerfulness of $n$ become statements about how close $w$ is,
at each prime, to these zeros.

Take the splitting field $E$ of $\Phi_a(U)(U^2+U+1)$ over $\Q$, and
fix a primitive cube root of unity $\zeta\in E$. This Galois field has
no real embedding. For each of the $24$ roots $U$ of $\Phi_a$, counted
with multiplicity, put
\[
 P_U=(1-U:\ \zeta-\zeta^2U)\in\PP^1(E).
\]
For $a\ge36$ these points are nonreal at every embedding, hence nonrational.

\subsection{Two bounds for one quantity}
Write $a=x^3y^4z^5$ with $yz$ squarefree, which is possible exactly when $a$ is cube-full,
and define the \emph{weight}
\[
 W(a)=x^6y^{11}z^{16}=\prod_{p^m\,\|\,a}p^{\,2m+3(m\bmod 3)} .
\]
The set of primes is $S=\{2,3\}\cup\{p:p\mid an\}$. Write
$s_p$ for the local score defined in Appendix~\ref{app:scores} at
$m=\operatorname{ord}_p(a)$ and $r=\operatorname{ord}_p(n)$.
Let $c_0=\frac{11}{12}\log2+\frac4{15}\log3$. With the sum over the
four roots $w$ of $(w-1)(w-9)^3+64aw^3$ counted with multiplicity, set
\begin{align*}
 M(a)&=\tfrac14\sum_w\log(1+|w|^{1/3})+\tfrac12\log3,\\
 \operatorname{exc}(a,n)&=\sum_{p\in S}s_p\log p-M(a)-\frac{\cA+c_0}{4/3}.
\end{align*}
The same quantity measures the arithmetic lower bound and the analytic
upper bound. The factor $3/2$ below is $2/R(f)$.

\begin{proposition}[Lower bound]\label{prop:lower}
If $n$ is powerful, $a=n+1$ is cube-full, $a\ge2^{60}$ and $W(a)\ge2^{200}$,
then $\operatorname{exc}(a,n)>\tfrac32\cdot0.0514157$.
\end{proposition}
\begin{proof}
Put $\rho=0.7894/8-1/12$. The prime estimates of Appendix~\ref{app:scores} give
\[
 \sum_{p\in S}s_p\log p\ge
 \tfrac1{12}\log a+\tfrac{\rho}{2}\log W(a)-0.09375\log2-0.60\log3.
\]
The checked estimates \lean{Profile366.arch_upper} and
\lean{Spectral93.fee_sharp} give
\[
 M(a)\le\tfrac1{12}\log a+\tfrac12\log2+\tfrac12\log3+0.010,
 \qquad \frac{\cA+c_0}{4/3}\le-0.64375.
\]
It follows that
$\operatorname{exc}(a,n)\ge100\rho\log2-0.59375\log2-1.1\log3+0.63375$.
This is strictly greater than $\frac32\cdot0.0514157$ by
\lean{Global366.bitTolerance_200}.
\end{proof}

The lower bound in this proof, multiplied by $2/3$, is approximately
$0.05141576234$. We round down to $0.0514157$ to retain strictness.
The last digits reflect the estimates and the chosen search region.

\begin{proposition}[Direct upper bound]\label{prop:upper}
Assume Hypothesis~\ref{hyp:S} with $\delta\ge0$. If $n$ is powerful,
$a=n+1$ is cube-full and $a\ge36$, then
$\operatorname{exc}(a,n)\le\tfrac32\delta$.
\end{proposition}
\begin{proof}[Proof outline]
Fix a mark $P_U$ and use its displayed representative $\lambda_U$.
Write $h_\infty(\lambda_U)$ and $h_{\mathrm{fin}}(\lambda_U)$ for the
two parts of its height. The local calculation in
\lean{Global366.local_list} and \lean{Global366.cover_prices} gives
tests at $p\in S$ whose sum
$N_U=\sum_{p\in S}\sum_{v\mid p} n_v(D_v^0-w_vh(\alpha_v))$
satisfies, on averaging over the 24 marks,
\[
 \frac{1}{24}\sum_U\bigl(N_U-\tfrac43 h_{\mathrm{fin}}(\lambda_U)\bigr)
 \ge \tfrac23\sum_{p\in S}s_p\log p .
\]
The local estimates are for the list of roots. No individual root has
to attain the average. At the remaining primes the cover gives unit
content and tests with zero weight and $D_v^0\ge0$.
Complete each family using these tests. A stable completion satisfies
\eqref{eq:S} by hypothesis. For an unstable completion the checked
inequality \lean{Global366.unstable_estimate} gives the bound with
zero tolerance. Restoring the scalar contacts in either case gives
\[
 N_U\le \tfrac43 h(P_U)+(\cA+c_0)/2+\delta .
\]
The archimedean mean of $h_\infty(\lambda_U)$ is $M(a)/2$, since
$\|\lambda_U\|^2=\sqrt3(1+|U|^2)$ and each $w=U^6$ has six lifts.
Averaging the last bound cancels the finite heights. Multiplication by
$3/2$ gives the asserted estimate.
\end{proof}

\subsection{Conclusion}
Hypothesis~\ref{hyp:F} forces $W(a)>2^{200}$ for any solution.
The identity $a^{16}=W(a)^5(x^2y)^9$ then implies $a>2^{60}$.
By monotonicity one may take $\delta=0.0514157$.
The two propositions give incompatible bounds, proving
Theorem~\ref{thm:main}. The direct argument uses the chosen tests at
their original weights. There is no discretization loss.

\section{The finite verification}\label{sec:scan}

\begin{hypothesis}[Finite search]\label{hyp:F}
For all positive integers $x,y,z$ with $yz$ squarefree, $x^3y^4z^5>1$ and
$x^6y^{11}z^{16}\le2^{200}$, the integer $x^3y^4z^5-1$ is not powerful.
\end{hypothesis}

The domain consists of $21{,}526{,}908{,}667$ triples in $350{,}481$ rows indexed by
$(y,z)$, with $x\le10{,}822{,}639{,}409$ and $a=x^3y^4z^5\le2^{100}$. For a fixed row put
$k=y^4z^5$. A candidate is rejected when some prime $p\le L$ divides $kx^3-1$ exactly once,
where $(L+1)^5$ exceeds $kx^3-1$. The sieve uses the roots of $kx^3\equiv1$
modulo $p$ and $p^2$. For a survivor, the part of $kx^3-1$ free of primes up to $L$ has at
most four prime factors counted with multiplicity. The allowed exponent
patterns are empty, $(2)$, $(3)$, $(4)$ and $(2,2)$, precisely the
squares and cubes in this range.

Two earlier traversals shared row generation and modular root code.
A third C++ implementation generated its own rows, solved the modular
equations separately and counted each prime divisor once before
subtracting its square-divisibility indicator. In this run
$1{,}526{,}717{,}781$ candidates survived that sieve. All three programs
reported zero powerful predecessors. The third implementation checked
the endpoints of all $350{,}481$ rows by a second method and passed
$31{,}749$ trial-factorization controls, including $29$ positives.
A rerun of the third program with GCC on x86-64 Linux reproduced all
the counters from the Apple Clang run on arm64, including zero hits.
A separate count from the defining inequality reproduced the number
of triples. This count checks the size of the domain only. The rerun
uses the same search code.

A fourth program was written separately, in C, from the statement of
Hypothesis~\ref{hyp:F}. It examined the same $21{,}526{,}908{,}667$
triples and found no powerful predecessor. For each row it sieves by
the roots of $kx^3\equiv1$ modulo every prime $p\le L$ and their lifts
modulo $p^2$. It checks each root and each lift by substitution and
the number of roots against the cubic residue criterion, and it
classifies the residues modulo $p^2$ directly for $p<50$. The
$322{,}254$ rows with fewer than $100$ values of $x$ are done by
trial division. The two methods agree on $296$ rows or pieces of rows
of the domain. With the sign reversed the sieve finds $2^3+1$ and
$23^3+1$, and no other powerful value of $x^3+1$ for
$x\le3\cdot10^7$. For $120$ synthetic choices of coefficient and
sign, both methods agree with complete factorizations on all inputs,
including $50$ hits representing $38$ distinct integers. A rerun of
this program with Apple Clang on arm64 reproduced every record.
Hypothesis~\ref{hyp:F} remains explicit in Lean.

\section{Verification status}\label{sec:status}

\subsection*{What is proved}
Theorem~\ref{thm:bound} and the implication of Theorem~\ref{thm:main}
are proved in Lean~4.34.1 with a pinned Mathlib. The wrapper stating
the two theorems, the $417$ project modules it needs and the upstream
files are public at~\cite{Repo}; the remaining project modules are not
needed for these theorems and are not included there. The full development
comprises $1{,}674$ project modules and $809$ upstream files
of~\cite{OAIrepo}; its $23{,}887$ declarations depend on no axiom
other than \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound}. It was built on two machines, under macOS on arm64
and under Linux on x86-64, and the two logs agree in all lines after
the line naming the platform.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration \\
\midrule
$k$-full & \lean{Nat.Full}\\
Hypothesis~\ref{hyp:S} & \lean{Global366.ImaginaryStableSlack}\\
Hypothesis~\ref{hyp:F} & \lean{Weighted93.Predecessors200}\\
Theorem~\ref{thm:main} & \lean{Global366.SlotEnergy.direct_of_le}, \lean{direct_solution}\\
Theorem~\ref{thm:bound} & \lean{Consecutive366.original_bound}\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{What is not proved}
Hypothesis~\ref{hyp:S} is not proved for any tolerance. It follows
from~\cite[Theorem~2.1]{OAI} by Proposition~\ref{prop:special}, and
that theorem is stated in a preprint whose proof has not been
formalized and which we have not verified. The specialization of
Proposition~\ref{prop:special} is itself a comparison of definitions
on paper and is outside the Lean proof. Hypothesis~\ref{hyp:F} rests
on the four programs of Section~\ref{sec:scan}, which run outside
Lean. Corollary~\ref{cor:cond} is therefore conditional in three
respects: on the theorem of~\cite{OAI}, on the specialization, and on
the search. Problem~366 remains open.

\subsection*{Provenance}
The proofs and this paper were created with two AI systems,
GPT-6.3 Astra (OpenAI, used through Codex) and Claude Fable~5.2
(Anthropic). Under the direction of Nathan Dae Hyun Nam, who takes responsibility for
this paper, Codex wrote the Lean development and
the first three search programs. Claude wrote the
first draft of the manuscript, which Codex revised, and prepared this
shortened version. Claude also reviewed selected proofs against the sources at the level
of their statements, carried out the second build, and wrote and ran
the fourth search program. Most of the Lean proofs have been read
only by the program that wrote them, and their correctness rests on
the Lean kernel. Human review so far is limited to the two parts of
Proposition~\ref{prop:special} described there. No human has checked the
remaining parts of that proposition or read the Lean proofs.

\appendix
\section{The local scores}\label{app:scores}

This appendix specifies the real number in Propositions~\ref{prop:lower}
and~\ref{prop:upper}. For the pairs under consideration,
$m=\operatorname{ord}_p(a)$ is zero or at least three and
$r=\operatorname{ord}_p(n)$ is zero or at least two. At most one is
positive. All decimals in this appendix are exact rationals.

In reciprocal frequency $s$ put
$L_1(c,w,s)=\min(w/(2s),c-w/(2s))$ and
$L_2(c,d,w,s)=\min(w/s,d,2c-w/s)$. Define
\begin{align*}
 I(c,d,w,F)&=\tfrac32\bigg(
  \int_{1/5}^{4/15}L_1(c,w,s)\,ds+
  \int_{4/15}^{4/5}L_2(c,d,w,s)\,ds\\
 &\hspace{35mm}+\int_{4/5}^1L_1(c,w,s)\,ds-\tfrac w4\log F\bigg),\\
 P(c,d,V)&=I(c,d,V_1,4/3)+I(c,d,V_2,12).
\end{align*}
For use below put $b(c)=c(0.41336,0.27745)$,
$h=(0.72,0.47)$ and $j=(0.42,0.27745)$.

\paragraph{Primes $p\ge5$.}
When $m=0$ put $s_p=0$. Otherwise $s_p=P(m,m-1,V)/8$, where
\[
 V=\begin{cases}
 b(m)&m\equiv0\pmod3,\\
 (m/4)(1.69805,1.24854)&m\equiv1\pmod3,\\
 (m/5)(2.14788,1.63204)&m\equiv2\pmod3.
 \end{cases}
\]

\paragraph{The prime 2.}
Let $B(w)=\tfrac38\max(0,\min(1,7/4-4w))$. The score is
\[
 s_2=\begin{cases}
 -3/32&m=0,\\
 9/40&m=3,\\
 P(3/2,1,b(3/2))/2&m=4,\\
 \big(P(7/4,1/2,j)+B(j_1)+B(j_2)\big)/2&m=5,\\
 P(2,1,h)/2&m=6,\\
 \big(P(m-4,m-5,b(m-4))+3P(2,1,h)\big)/8&m\ge7.
 \end{cases}
\]

\paragraph{The prime 3.}
When $m=0$ put $s_3=-3/5$ for every allowed $r$.
For $m\ge3$ write $c=m-3/2$ and use
\[
 V=\begin{cases}
 (0.38,0.6451)&m=3,\\
 (1.0046,b(7/2)_2)&m=4,\\
 (b(c)_1,b(c+1)_2)&m\ge5 .
 \end{cases}
\]
Then $8s_3=1+I(c,c-1,V_1,4/3)+I(c+1,c,V_2,12)-22/5$.

\paragraph{Lower estimate.}
With $\rho=0.7894/8-1/12$ the verified bound for each row is
\[
 s_p\ge\tfrac{m}{12}+\tfrac{\rho}{2}\big(2m+3(m\bmod3)\big)
    -0.09375\,{\bf1}_{p=2}-0.60\,{\bf1}_{p=3}.
\]
The formal proof integrates the minima piecewise. The parameters in a
fixed residue class scale linearly for $p\ge5$, and the second argument
of $I$ can be decreased for a lower bound. The special rows use separate
estimates at $2$ and $3$. Multiplying by $\log p$ and summing gives the
first inequality of Proposition~\ref{prop:lower}.

\end{document}